\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\setlist{leftmargin=2.2em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem*{thmA}{Theorem A}
\newtheorem*{thmB}{Theorem B}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\Oc}{\mathcal{O}}
\newcommand{\NOE}{\mathrm{OE}}
\newcommand{\Bt}{\mathfrak{B}}
\newcommand{\Bh}{\mathfrak{B}^{1/2}}

\title[Odd-even partitions]{The number of odd-even partitions: a parity term governed by the volume of the ideal tetrahedron}
\author{Mario Klingemann}
\address{Munich, Germany}
\date{28 December 2026}

\begin{document}

\begin{abstract}
Let $\NOE(n)$ be the number of partitions of $n$ whose parts alternate in parity, the smallest part being odd (Andrews). Jang proved $\NOE(n)\sim e^{\pi\sqrt{n/5}}/(2\sqrt5\,n^{3/4})$. We show that behind this main term there is a term with the sign $(-1)^n$, governed by the volume $V=\mathrm{Cl}_2(\pi/3)$ of the regular ideal tetrahedron: $\NOE(n)=M^*(n)+(-1)^n(V/(6\pi^2))^{1/4}n^{-3/4}e^{\sqrt{Vn}}[\cos(\sqrt{Vn}+3\pi/8)+O(n^{-1/2})]$, where $M^*(n)$ is the part of Cauchy's integral over a short arc at $q=1$; the parity term has an expansion to every order in Bessel functions with coefficients in $\Q(\sqrt{-3})$, and $M^*(n)$ one with coefficients in $\Q(\sqrt5)$, which begins with Jang's term. For the integers $c(n)=\sum_k(-1)^k\NOE(n-k^2)$, the coefficients of $\theta_4$ times the generating function, no integral is left: $c(n)=(-1)^n3^{-1/4}n^{-1/2}e^{\sqrt{Vn}}[\cos(\sqrt{Vn}+\pi/4)+O(n^{-1/2})]$, again to every order, so that $\sqrt V$ is the exponential rate of growth of this sequence in $\sqrt n$. By identities of Ramanujan the same expansion holds for the coefficients of a third series of the lost notebook. The proofs use the circle method with two arcs and an exact integral formula for the generating function; they need no modular transformation and no computer-assisted estimate. The results, except the corollary on the third series, are formalised in Lean~4.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Odd-even partitions}
Let $\NOE(n)$ be the number of partitions of $n$ whose parts, in ascending order, alternate in parity and begin with an odd part. Andrews \cite{A} found this function behind an entry of Ramanujan's lost notebook: its generating function is
\[
\Oc(q)=\sum_{n\ge0}\NOE(n)\,q^n=\sum_{m\ge0}\frac{q^{m(m+1)/2}}{(q^2;q^2)_m}=1+q+2q^3+2q^5+q^6+3q^7+\cdots
\]
\cite[(1.1)]{A}. The series is of Nahm's type, and it is not modular (this is noted in \cite{J}, from Zagier's list of such sums). Jang \cite{J} determined the main term,
\begin{equation}\label{eq:jang}
\NOE(n)\sim\frac{e^{\pi\sqrt{n/5}}}{2\sqrt5\,n^{3/4}}\qquad(n\to\infty),
\end{equation}
by a Tauberian theorem; the exponent $\pi/\sqrt5=1.405$ comes from the point $q=1$, where $\Oc(e^{-t})$ grows like $e^{\pi^2/(20t)}$.

This paper is about the second point of the unit circle that matters, $q=-1$. There $\Oc$ does not grow on the radius: it is bounded and oscillates (Corollary \ref{cor:radius}),
\[
\sum_{n\ge0}(-1)^n\,\NOE(n)\,e^{-nt}=2\cdot3^{-1/4}\cos\Bigl(\frac V{2t}+\frac\pi4\Bigr)+O(t)\qquad(t\to0+),
\]
where
\[
V=\mathrm{Cl}_2(\pi/3)=\sum_{k\ge1}\frac{\sin(k\pi/3)}{k^2}=1.0149416\ldots
\]
is the volume of the regular ideal tetrahedron in hyperbolic $3$-space. Off the radius each of its two halves in \eqref{eq:split} is exponentially large on one side, of the size $e^{V/(4t)}$ at the best angle. This produces a term of the size $e^{\sqrt{Vn}}$ in $\NOE(n)$ with the sign $(-1)^n$ and a cosine: the numbers $\NOE(n)$ for even and for odd $n$ lie alternately above and below a common smooth main term, and the roles change with the frequency $\sqrt V/(2\pi)$ in $\sqrt n$.

\subsection{Results}
Let $M^*(n)$ be the part of Cauchy's integral for $\NOE(n)$ on the circle $|q|=e^{-t_n}$, $t_n=(V/(4n))^{1/2}$, over the arc within the angle $\sqrt{15}\,t_n=1.95\,n^{-1/2}$ of $q=1$ (Section \ref{sec:OE}).

\begin{thmA}[Theorems \ref{thm:parity}, \ref{thm:arc}]
As $n\to\infty$,
\[
\NOE(n)=M^*(n)+(-1)^n\Bigl(\frac V{6\pi^2}\Bigr)^{1/4}n^{-3/4}\,e^{\sqrt{Vn}}\Bigl[\cos\Bigl(\sqrt{Vn}+\frac{3\pi}8\Bigr)+O(n^{-1/2})\Bigr],
\]
and more precisely, for every $J\ge1$,
\[
\NOE(n)=M^*(n)+(-1)^n\,\re\Bigl[(1+i)\,(2/\sqrt3)^{1/2}\sum_{j<J}b_j\,\Bt_j(\tfrac{iV}2,n)\Bigr]+O\bigl(n^{-3/4-J/2}e^{\sqrt{Vn}}\bigr),
\]
with $\Bt_j(A,n)=(A/n)^{(j+1)/2}I_{j+1}(2\sqrt{An})$ and explicit numbers $b_j\in\Q(\sqrt{-3})$, $b_0=1$, $b_1=-\frac{17\sqrt3}{216}i$. The arc integral has the expansion $M^*(n)=(2/\sqrt5)^{1/2}\sum_{j<J}a_j\,\Bt_j(\frac{\pi^2}{20},n)+O(n^{-3/4-J/2}e^{\pi\sqrt{n/5}})$ with $a_j\in\Q(\sqrt5)$, whose first term is \eqref{eq:jang}.
\end{thmA}

The first formula says where the parity term comes from and what it is; it does not express $\NOE(n)$ in closed terms, because $M^*(n)$ is an integral. One cannot replace $M^*(n)$ by a fixed number of terms of its expansion: the error would be far above the parity term, whose relative size is $e^{-0.39\sqrt n}$. We come back to this in Section \ref{sec:beyond}. There is, however, a statement in which no integral is left. The theta function $\theta_4(q)=\sum_{k\in\Z}(-1)^kq^{k^2}$ is exponentially small at $q=1$ and removes the main term.

\begin{thmB}[Theorem \ref{thm:theta}, Corollary \ref{cor:rate}]
Let $c(n)=\sum_{k\in\Z}(-1)^k\,\NOE(n-k^2)$, the coefficients of $\theta_4(q)\,\Oc(q)$. Then
\[
c(n)=(-1)^n\,3^{-1/4}\,n^{-1/2}\,e^{\sqrt{Vn}}\Bigl[\cos\Bigl(\sqrt{Vn}+\frac\pi4\Bigr)+O(n^{-1/2})\Bigr],
\]
and for every $J\ge1$
\[
c(n)=(-1)^n\sqrt\pi\;\re\Bigl[(1+i)\,(2/\sqrt3)^{1/2}\sum_{j<J}b_j\,\Bh_j(\tfrac{iV}2,n)\Bigr]+O\bigl(n^{-(J+1)/2}e^{\sqrt{Vn}}\bigr),
\]
where $\Bh_j(A,n)=(A/n)^{(2j+1)/4}I_{-j-1/2}(2\sqrt{An})$ are elementary functions. In particular
\[
\limsup_{n\to\infty}\frac{\log|c(n)|}{\sqrt n}=\sqrt{\mathrm{Cl}_2(\pi/3)}\,,
\]
and $(-1)^nc(n)$ changes its sign infinitely often.
\end{thmB}

So the square root of the volume of the ideal tetrahedron is the rate of growth of an integer sequence that is made from the numbers of odd-even partitions by an alternating sum over the squares. Tables \ref{tab:A} and \ref{tab:B} show both theorems at work.

\begin{table}[h]
\small
\begin{tabular}{r|l|l|l|r}
$n$&$\NOE(n)$&$M^*(n)$&$W^*(n)$&$\NOE-M^*-(-1)^nW^*$\\\hline
$100$&$8736$&$8661.544$&$75.873$&$-1.42$\\
$101$&$9136$&$9222.665$&$92.377$&$5.71$\\
$400$&$3930015413$&$3931807069.2$&$-1791828.8$&$173$\\
$401$&$4066601880$&$4064732918.8$&$-1869257.8$&$-297$\\
$1600$&$2.23750713046\cdot10^{21}$&$2.23750749357\cdot10^{21}$&$-3.631124\cdot10^{14}$&$6.92\cdot10^8$\\
$1601$&$2.27608253654\cdot10^{21}$&$2.27608217246\cdot10^{21}$&$-3.640804\cdot10^{14}$&$-6.63\cdot10^8$
\end{tabular}
\caption{Theorem A. $W^*(n)$ is the integral over the arc at $q=-1$, which is the parity term up to exponentially smaller terms; the two integrals were computed numerically.}\label{tab:A}
\end{table}

\begin{table}[h]
\begin{tabular}{r|r|r}
$n$&$c(n)$&$\bigl(c(n)/((-1)^n3^{-1/4}n^{-1/2}e^{\sqrt{Vn}})-\cos(\sqrt{Vn}+\frac\pi4)\bigr)\sqrt n$\\\hline
$100$&$-240$&$0.022$\\
$101$&$174$&$-0.069$\\
$400$&$-10487763$&$0.026$\\
$401$&$11221324$&$0.023$\\
$1600$&$-5.8584161271\cdot10^{15}$&$-0.083$\\
$1601$&$5.9119895987\cdot10^{15}$&$-0.084$\\
$6400$&$9.1227547583\cdot10^{32}$&$0.045$\\
$6401$&$-9.1974445886\cdot10^{32}$&$0.046$
\end{tabular}
\caption{Theorem B. The left column is an integer; nothing is subtracted.}\label{tab:B}
\end{table}

By two identities of Ramanujan, proved by Andrews, $\theta_4(q)\Oc(q)=v_1(-q)-2P(q)$ with two further series of the lost notebook (Section \ref{sec:theta}). The coefficients of $v_1$ were determined by Folsom, Males, Rolen and Storzer \cite{FMRS}; they are of the size $e^{(\sqrt V/2)\sqrt n}$. Hence the coefficients of $-2P$ have the same expansion as $c(n)$ to every order (Corollary \ref{cor:P}).

\subsection{Method}
The proofs use the circle method with two arcs, and one exact formula (Lemma \ref{lem:integral}):
\[
\Oc(e^{-\tau})=\frac1{\sqrt{2\pi\tau}}\int_\R\frac{e^{-u^2/(2\tau)}}{(e^{-\tau/2+iu};e^{-2\tau})_\infty}\,du\qquad(\re\tau>0),
\]
and the same with a factor $\pm i$ in the product for the two halves of $\Oc(-e^{-\tau})$. The integrand is a Gaussian times the reciprocal of an infinite product. Near $q=\pm1$ the product is $\exp(\mathrm{Li}_2/(2\tau))$ times explicit corrections, to every order (Lemma \ref{lem:product}), and the integral is of Laplace's type with a complex parameter: at $q=1$ the saddle lies on the imaginary axis at $i\log\frac{1+\sqrt5}2$, with the critical value $\pi^2/20$; at $q=-1$ it lies on the real axis, at the point where the dilogarithm is taken at $e^{i\pi/3}$, with the critical value $\frac i2\mathrm{Cl}_2(\pi/3)$. This is where the volume enters. On the rest of the circle the absolute value of the integrand is bounded by a classical majorant, which gives $|\Oc|\le\exp(\pi^2/(48t)+\dots)$ there (Lemma \ref{lem:circle}); and $\pi^2/48<V/4$ is all that is needed. No modular transformation is used, and no computer-assisted estimate.

\subsection{What is known}
The main term \eqref{eq:jang} is Jang's theorem \cite[Theorem 1.1]{J}; it is stated there without an error term. That the coefficients of a function with an expansion of this kind at $q=1$ have a full asymptotic series is a general statement of Garoufalidis and Zagier \cite[Theorem 6.1]{GZ}, which covers the expansion of the main term; it says nothing about a second, exponentially smaller term. Folsom, Males, Rolen and Storzer \cite{FMRS} proved oscillating asymptotics, with the same constant $V$, for the coefficients of $v_1$, where the roots of unity of order $4$ lead; they note that $v_1$ is close to Jang's function and do not treat it. Kalita, Kundu, Storzer and Wang \cite[Theorem B]{KKSW} proved the leading term for the coefficients of three more of Andrews's series, among them $1-P$; this is the first term of Corollary \ref{cor:P}, and with \cite{FMRS} and Ramanujan's identities it gives the first term of Theorem B. We did not find the parity term of $\NOE(n)$, nor the expansions to every order, in the literature; the sequence $\NOE(n)$ is A179049 in the OEIS, where only \eqref{eq:jang} is recorded, and the sequence $c(n)$ is not in the OEIS. Details are in Section \ref{sec:beyond}.

\section{Notation and the integral formula}\label{sec:integral}

Throughout, $q=e^{-\tau}$ with $\re\tau>0$, $Q=q^2=e^{-2\tau}$ and
\[
\tau=t-i\theta=t(1+i\sigma),\qquad t>0 .
\]
For $|c|=1$ let
\[
g_c(\tau)=\sum_{n\ge0}\frac{c^n\,e^{-\tau n(n+1)/2}}{(Q;Q)_n},\qquad\Phi_c(u)=-\frac{u^2}2+\frac12\,\mathrm{Li}_2(c\,e^{iu}).
\]
So $g_1(\tau)=\Oc(e^{-\tau})$, and because $(-1)^{n(n+1)/2}=\frac12(1+i)\,i^n+\frac12(1-i)(-i)^n$,
\begin{equation}\label{eq:split}
\Oc(-e^{-\tau})=\tfrac12(1+i)\,g_i(\tau)+\tfrac12(1-i)\,g_{-i}(\tau),\qquad g_{-i}(\tau)=\overline{g_i(\bar\tau)} .
\end{equation}
We write $V=\mathrm{Cl}_2(\pi/3)=1.0149416\ldots$, where $\mathrm{Cl}_2(x)=\sum_{k\ge1}\sin(kx)/k^2$ is Clausen's function; $V$ is the volume of the regular ideal tetrahedron in hyperbolic space. Further
\[
\lambda=\sqrt{15},\qquad\mathcal S=\{t(1+i\sigma):\ t>0,\ |\sigma|\le\lambda\},\qquad\varphi=\tfrac12(1+\sqrt5),\quad L=\log\varphi,
\]
\[
A_0=\frac{\pi^2}{20},\qquad A_1=\frac{iV}2,\qquad t_n=\Bigl(\frac V{4n}\Bigr)^{1/2},\qquad C_0=\Bigl(\frac V{6\pi^2}\Bigr)^{1/4}.
\]
The letter $C$ denotes positive constants, not always the same, which do not depend on $\tau$, $n$ and the variables of integration; they may depend on the number $J$ of terms of an expansion. All roots and logarithms are principal values.

\begin{lemma}[the integral formula]\label{lem:integral}
For $\re\tau>0$ and $|c|=1$,
\[
g_c(\tau)=\frac1{\sqrt{2\pi\tau}}\int_{\R}\frac{e^{-u^2/(2\tau)}}{(c\,e^{-\tau/2+iu};Q)_\infty}\,du .
\]
With $\tilde u=u+i\tau/2$ the same formula reads
\begin{equation}\label{eq:shifted}
g_c(\tau)=\frac{e^{\tau/8}}{\sqrt{2\pi\tau}}\int_{\R+i\tau/2}\frac{e^{i\tilde u/2}\,e^{-\tilde u^2/(2\tau)}}{(c\,e^{i\tilde u};Q)_\infty}\,d\tilde u ;
\end{equation}
the line $\R+i\tau/2$ is horizontal, at the height $t/2$.
\end{lemma}

\begin{proof}
$c^ne^{-\tau n(n+1)/2}=e^{-\tau n^2/2}z^n$ with $z=c\,e^{-\tau/2}$, and $e^{-\tau n^2/2}=(2\pi\tau)^{-1/2}\int_\R e^{-u^2/(2\tau)+inu}\,du$, the Fourier transform of a Gaussian with $\re(1/\tau)>0$. So the $n$-th term of $g_c$ is $(2\pi\tau)^{-1/2}\int e^{-u^2/(2\tau)}(ze^{iu})^n/(Q;Q)_n\,du$. Sum and integral may be exchanged, because $|ze^{iu}|=e^{-t/2}<1$, $|(Q;Q)_n|\ge(|Q|;|Q|)_\infty>0$ and $\int|e^{-u^2/(2\tau)}|\,du<\infty$. By Euler's identity, $\sum_nw^n/(Q;Q)_n=1/(w;Q)_\infty$ for $|w|<1$. For \eqref{eq:shifted} expand $(\tilde u-i\tau/2)^2$.
\end{proof}

\section{The product in a sector}\label{sec:product}

\begin{lemma}\label{lem:product}
\textup{(a)} For $|Q|<1$ and $|z|<1$: $\ \log\dfrac1{(z;Q)_\infty}=\displaystyle\sum_{m\ge1}\frac{z^m}{m(1-Q^m)}$. Hence, for $|z|=e^{-t/2}$ and $Q=e^{-2t+i\beta}$ with real $\beta$,
\[
\log\Bigl|\frac1{(z;Q)_\infty}\Bigr|\le S(t,\beta):=\sum_{m\ge1}\frac{e^{-mt/2}}{m\,|1-e^{-2mt+im\beta}|}.
\]
\textup{(b)} Let $K\ge1$ and $0<\delta_0\le1$. For $\tau\in\mathcal S$ with $|\tau|\le1/(4K)$, $Q=e^{-2\tau}$, and $|z|\le1$, $|1-z|\ge\delta_0$:
\[
\log\frac1{(z;Q)_\infty}=\frac{\mathrm{Li}_2(z)}{2\tau}-\frac12\log(1-z)+\sum_{k=1}^{K-1}\frac{B_{2k}\,(2\tau)^{2k-1}}{(2k)!}\,\mathrm{Li}_{2-2k}(z)+R_K(z,\tau),
\]
with $|R_K(z,\tau)|\le C\,|\tau|^{2K-1}/\delta_0^{2K-1}$; the $B_{2k}$ are the Bernoulli numbers, and $C$ depends on $K$ only.

\textup{(c)} For $\tau\in\mathcal S$ and $|z|\le e^{-t/2}$: $\ |R_1(z,\tau)|\le C$.
\end{lemma}

\begin{proof}
(a) $-\log(1-zQ^j)=\sum_mz^mQ^{jm}/m$, and the double series converges absolutely; sum over $j$.

(b) Let $r_K(y)=\frac1{1-e^{-y}}-\frac1y-\frac12-\sum_{k=1}^{K-1}B_{2k}y^{2k-1}/(2k)!$. This is the remainder of the Laurent series of $1/(1-e^{-y})$ at $0$, so $r_K(y)=O(y^{2K-1})$ at $0$, and $r_K$ is analytic in the closed sector $|\arg y|\le\arctan\lambda$, because the poles of $1/(1-e^{-y})$ other than $0$ are on the imaginary axis. For $|z|<1$, by (a) and $\sum_mm^{2k-2}z^m=\mathrm{Li}_{2-2k}(z)$, the formula holds with
\[
R_K(z,\tau)=\sum_{m\ge1}z^mf(m),\qquad f(x)=\frac{r_K(2\tau x)}x,
\]
all series converging absolutely. For $|z|<1$ and a sequence with $\sum|z|^m|f(m)|<\infty$, summation by parts gives $(1-z)\sum_{m\ge1}z^mf(m)=zf(1)+z\sum_{m\ge1}z^m\Delta f(m)$, $\Delta f(m)=f(m+1)-f(m)$. Applied $N=2K-1$ times, with $\zeta=z/(1-z)$:
\[
R_K=\sum_{i=0}^{N-1}\zeta^{i+1}\Delta^if(1)+\zeta^N\sum_{m\ge1}z^m\Delta^Nf(m).
\]
For $1\le m\le N+1$ we have $|2\tau m|\le1$, so $|f(m)|\le C|\tau|^{2K-1}$ and $|\Delta^if(1)|\le2^iC|\tau|^{2K-1}$. Further $\Delta^Nf(m)=\int_{[0,1]^N}f^{(N)}(m+s_1+\dots+s_N)\,ds$, so $\sum_{m\ge1}|\Delta^Nf(m)|\le\int_1^\infty|f^{(N)}(x)|\,dx$. With $\rho(y)=r_K(y)/y$ we have $f(x)=2\tau\rho(2\tau x)$, $f^{(N)}(x)=(2\tau)^{N+1}\rho^{(N)}(2\tau x)$, and $\int_1^\infty|f^{(N)}|\,dx\le|2\tau|^N\int_0^\infty|\rho^{(N)}(e^{i\arg\tau}s)|\,ds$. Now $\rho(y)=\rho_1(y)-\sum_{k<K}B_{2k}y^{2k-2}/(2k)!$ with $\rho_1(y)=\frac1{y(1-e^{-y})}-\frac1{y^2}-\frac1{2y}$, and the polynomial has the degree $2K-4<N$, so $\rho^{(N)}=\rho_1^{(N)}$. The function $\rho_1$ is analytic in the closed sector, and $\rho_1(y)=\frac1{2y}-\frac1{y^2}+\frac{e^{-y}}{y(1-e^{-y})}$ there, with $\re y\ge|y|/4$; so $|\rho_1^{(N)}(y)|\le C\min(1,|y|^{-N-1})$ in the sector, and the integral is at most $C$. Together, since $|\zeta|\le1/\delta_0$, we get $|R_K|\le C|\tau|^{2K-1}\delta_0^{-N}$ for $|z|<1$, $|1-z|\ge\delta_0$. Both sides of the formula are continuous on $|z|\le1$, $z\ne1$ (the zeros of $(z;Q)_\infty$ are $1$ and the points $Q^{-j}$ outside the unit disc, and the $\mathrm{Li}_{2-2k}$ with $k\ge1$ are rational with the only pole at $1$), so formula and bound hold there.

(c) Here $r=r_1$ satisfies $|r(y)|\le C\min(|y|,1)$ in the sector, so $\sum_m|z|^m|r(2m\tau)|/m\le C\sum_{m\le1/|\tau|}2|\tau|+C\sum_{m>1/|\tau|}e^{-mt/2}/m\le2C+C\bigl(1+\int_{1/|\tau|}^\infty e^{-xt/2}\,dx/x\bigr)$, and the integral is bounded because $t/|\tau|\ge(1+\lambda^2)^{-1/2}=\frac14$.
\end{proof}

\section{The circle away from $q=\pm1$}\label{sec:circle}

\begin{lemma}\label{lem:circle}
Let $0<t\le\frac14$, $N=\lfloor t^{-1/2}\rfloor$, $\beta$ real, and let $h,k$ be coprime integers with $1\le k\le N$ and $|\beta/(2\pi)-h/k|\le1/(kN)$; they exist by Dirichlet's theorem.
\begin{itemize}
\item[(a)] If $k\ge2$: $\ S(t,\beta)\le\dfrac{\pi^2}{12k^2t}+C\,t^{-1/2}\log(1/t)$.
\item[(b)] If $k=1$: $\ S(t,\beta)\le\dfrac{\pi^2}{6\,|2t-i\beta_0|}+C\,t^{-1/2}\log(1/t)$, with $\beta_0=\beta-2\pi h$.
\item[(c)] For $q=e^{-t+i\theta}$ with $\lambda t\le|\theta|\le\pi-\lambda t$:
\[
|\Oc(q)|\le2\,t^{-1/2}\exp\Bigl(\frac{\pi^2}{48\,t}+C\,t^{-1/2}\log(1/t)\Bigr).
\]
\end{itemize}
\end{lemma}

\begin{proof}
Put $\alpha=\beta/(2\pi)$ and $Q=e^{-2t+i\beta}$. For every $m$, $|1-Q^m|\ge1-e^{-2mt}$, and $1/(1-e^{-x})\le1/x+1$ for $x>0$. Hence the terms of $S$ with $m>N/2$ contribute at most $\sum_{m>N/2}\bigl(\frac1{2m^2t}+\frac{e^{-mt/2}}m\bigr)\le\frac2{Nt}+\log(4/t)\le4t^{-1/2}+\log(4/t)$, because $\sum_{m>N/2}m^{-2}\le4/N$ and $N\ge t^{-1/2}/2$.

(a) Let $m\le N/2$. If $k$ divides $m$, $m=kj$: the term is at most $\frac1{2k^2j^2t}+\frac1{kj}$, and the sum over $j$ is at most $\frac{\pi^2}{12k^2t}+1+\log N$. If $k$ does not divide $m$: the distance $\|m\alpha\|$ of $m\alpha$ from the integers satisfies $\|m\alpha\|\ge\|mh/k\|-m|\alpha-h/k|\ge\frac1k-\frac1{2k}=\frac1{2k}$, and $|1-Q^m|^2=(1-|Q|^m)^2+4|Q|^m\sin^2(\pi m\alpha)$ gives $|1-Q^m|\ge4e^{-mt}\|m\alpha\|\ge\frac1k$, as $mt\le\frac12$. These terms contribute at most $k\sum_{m\le N/2}\frac1m\le N(1+\log N)$.

(b) Let $m\le N/2$ and $y=2t-i\beta_0$, so that $Q^m=e^{-my}$ and $|\im(my)|\le\frac N2\cdot\frac{2\pi}N=\pi$. The function $\frac1{1-e^{-w}}-\frac1w$ is bounded on $\re w\ge0$, $|\im w|\le\pi$ (it is continuous there and tends to $1$ at infinity), so $1/|1-Q^m|\le1/(m|y|)+C$, and these terms contribute at most $\pi^2/(6|y|)+C(1+\log N)$.

(c) By Lemma \ref{lem:integral} with $c=1$ and Lemma \ref{lem:product} (a),
\[
|\Oc(q)|\le(2\pi|\tau|)^{-1/2}\,e^{S(t,2\theta)}\int_\R e^{-u^2t/(2|\tau|^2)}\,du=(|\tau|/t)^{1/2}\,e^{S(t,2\theta)},
\]
and $|\tau|\le(t^2+\pi^2)^{1/2}<4$. Take $\beta=2\theta$. If $k\ge2$, (a) gives $S\le\pi^2/(48t)+\dots$. If $k=1$, then $|\beta_0|$ is twice the distance of $\theta$ from the multiples of $\pi$, at least $2\lambda t$, so $|2t-i\beta_0|\ge2t(1+\lambda^2)^{1/2}=8t$, and (b) gives the same bound.
\end{proof}

\begin{remark}\label{rem:circle}
$\lambda=\sqrt{15}$ is the value for which the two cases give the same constant $\pi^2/48$. What the proofs below need is a constant below $V/4=0.2537$, and $\pi^2/48=0.2056$. The majorant $S$ forgets all signs; it is small enough once the two arcs are removed, because the next largest contribution to $S$ comes from the roots of unity of order $4$ of $q$ ($k=2$) and is a quarter of the one at $k=1$.
\end{remark}

\section{The two exponents}\label{sec:exponents}

We use the classical Fourier series: for $0\le x\le2\pi$,
\begin{equation}\label{eq:fourier}
\re\mathrm{Li}_2(e^{ix})=\frac{\pi^2}6-\frac{x(2\pi-x)}4,\qquad\im\mathrm{Li}_2(e^{ix})=\mathrm{Cl}_2(x);
\end{equation}
$\mathrm{Cl}_2$ is odd and $2\pi$-periodic, $\mathrm{Cl}_2'(x)=-\log(2\sin\frac x2)$ on $(0,2\pi)$, with the maximum $V$ at $\pi/3$.

\begin{lemma}\label{lem:exponents}
\textup{(a)} For real $u$: $\re\Phi_i(u)\le-\frac38(u+\frac\pi6)^2$, with equality for $-\frac\pi2\le u\le\frac{3\pi}2$, and $\im\Phi_i(u)=\frac12\mathrm{Cl}_2(u+\frac\pi2)$, so $|\im\Phi_i(u)|\le V/2$. Further
\[
\Phi_i(-\tfrac\pi6)=\tfrac{iV}2,\qquad\Phi_i'(-\tfrac\pi6)=0,\qquad\Phi_i''(-\tfrac\pi6)=-\tfrac{\sqrt3}2\,e^{i\pi/6}.
\]
\textup{(b)} For real $u$ and $0\le s\le\lambda$: $\ \re\Phi_i(u)-s\,\im\Phi_i(u)\le(1+s^2)\,V/8$.

\textup{(c)} For real $v$ and $|s|\le1$ let $F=\re\Phi_1(v+iL)-s\,\im\Phi_1(v+iL)$. Then $F\le A_0-0.14\,v^2$ for $|v|\le1$, $F\le A_0-0.24$ for $1\le|v|\le3$, and $F\le A_0-v^2/4$ for $|v|\ge3$. Further
\[
\Phi_1(iL)=A_0=\frac{\pi^2}{20},\qquad\Phi_1'(iL)=0,\qquad\Phi_1''(iL)=-\Bigl(1+\frac\varphi2\Bigr).
\]
\textup{(d)} For real $u$: $\ \dfrac{\re\Phi_1(u)-s\,\im\Phi_1(u)}{1+s^2}\le\begin{cases}0.483&(1\le|s|\le\lambda),\\0.482&(1\le|s|\le2),\\0.305&(2\le|s|\le\lambda).\end{cases}$ For $|u|\ge2\pi$ and $|s|\le\lambda$: $\ \re\Phi_1(u)-s\,\im\Phi_1(u)\le-u^2/4$.
\end{lemma}

\begin{proof}
(a) Let $x=u+\frac\pi2$. For $0\le x\le2\pi$, by \eqref{eq:fourier}, $\re\Phi_i=-\frac12(x-\frac\pi2)^2+\frac{\pi^2}{12}-\frac{x(2\pi-x)}8=-\frac38(x-\frac\pi3)^2$. For $u$ outside $[-\frac\pi2,\frac{3\pi}2]$ use $\re\mathrm{Li}_2\le\frac{\pi^2}6$: $\re\Phi_i(u)+\frac38(u+\frac\pi6)^2\le-\frac18(u+\frac\pi2)(u-\frac{3\pi}2)\le0$. At $u=-\frac\pi6$: $x=\frac\pi3$, $\mathrm{Li}_2(e^{i\pi/3})=\frac{\pi^2}{36}+iV$, so $\Phi_i=-\frac{\pi^2}{72}+\frac{\pi^2}{72}+\frac{iV}2$. With $w=ie^{iu}$: $\Phi_i'(u)=-u-\frac i2\log(1-w)$ and $\Phi_i''(u)=-1-\frac w{2(1-w)}$; at $w=e^{i\pi/3}$, $1-w=e^{-i\pi/3}$, so $\Phi_i'=\frac\pi6-\frac\pi6=0$ and $\Phi_i''=-1-\frac12e^{2\pi i/3}=-\frac34-\frac{i\sqrt3}4$.

(b) If $\mathrm{Cl}_2(u+\frac\pi2)\ge-V/2$, the left side is at most $sV/4\le(1+s^2)V/8$. Otherwise write $u+\frac\pi2=2\pi j-y$ with $0<y<\pi$ and $\mathrm{Cl}_2(y)>V/2$. Since $\mathrm{Cl}_2(y)\le y(1+\log\frac\pi{2y})$ (from $2\sin\frac x2\ge\frac{2x}\pi$), and this is below $V/2$ at $y=0.15$ and increasing there, $y>0.15$. Then $|u+\frac\pi6|=|2\pi j-y-\frac\pi3|\ge\frac\pi3+0.15$, so $\re\Phi_i\le-\frac38(1.197)^2<-0.537$, and the left side is at most $-0.537+sV/2\le(1+s^2)V/8$, because $\frac V8s^2-\frac V2s+\frac V8+0.537$ has the discriminant $\frac{V^2}4-\frac V2(\frac V8+0.537)<0$.

(c) Let $r=1/\varphi$, so that $1-r=r^2$ and $(1+r)/(1-r)=\varphi^3$. Then
\[
\re\Phi_1(v+iL)=-\frac{v^2-L^2}2+\frac12\sum_{k\ge1}\frac{r^k\cos(kv)}{k^2}\le\frac{L^2}2+\frac12\mathrm{Li}_2(r)-\frac{v^2}2-\frac r2(1-\cos v),
\]
and $\frac{L^2}2+\frac12\mathrm{Li}_2(1/\varphi)=\frac{\pi^2}{20}$ by the classical value $\mathrm{Li}_2(1/\varphi)=\frac{\pi^2}{10}-L^2$. The derivative of $\im\Phi_1(v+iL)$ in $v$ is $-L-\frac12\log|1-re^{iv}|=-\frac14\log\bigl(1+\frac{2r(1-\cos v)}{(1-r)^2}\bigr)$, which lies between $-\frac32L$ and $0$ and is at least $-\frac{\varphi^3}4v^2$. So $|\im\Phi_1(v+iL)|\le\min(\frac{\varphi^3}{12}|v|^3,\frac{3L}2|v|)$, with $\frac{\varphi^3}{12}<0.354$ and $\frac{3L}2<0.722$. Hence
\[
F-A_0\le-\frac{v^2}2-0.309\,(1-\cos v)+\min\bigl(0.354\,|v|^3,\ 0.722\,|v|\bigr).
\]
For $|v|\le1$: $0.354|v|^3\le0.354v^2$ and $1-\cos v\ge\frac{11}{24}v^2$, total at most $-(0.146+0.141)v^2$. For $1\le|v|\le1.45$ the function $-\frac{v^2}2-0.309(1-\cos v)+0.354v^3$ is convex (its second derivative $-1-0.309\cos v+2.124v$ is positive), with values below $-0.288$ and $-0.2438$ at the ends. For $|v|\ge1.45$ the function $-\frac{v^2}2-0.309(1-\cos v)+0.722v$ is decreasing, with the value $-0.276$ at $1.45$, and it is at most $-v^2/4$ for $v\ge3$. At $\tilde u=iL$: $e^{i\tilde u}=r$, $\Phi_1'=-iL-\frac i2\log(1-r)=0$, $\Phi_1''=-1-\frac r{2(1-r)}=-1-\frac\varphi2$.

(d) By the symmetry $\Phi_1(-u)=\overline{\Phi_1(u)}$ let $s\ge1$. For $|u|\le2\pi$, by \eqref{eq:fourier}, $\re\Phi_1(u)=\frac{\pi^2}{12}-\frac\pi4|u|-\frac38u^2$, and $-s\,\im\Phi_1(u)=-\frac s2\mathrm{Cl}_2(u)$ is positive only for $-\pi<u<0$ and for $\pi<u<2\pi$. In the second case the left side is at most $\frac{\pi^2}{12}-\frac{\pi^2}4-\frac{3\pi^2}8+\frac{\lambda V}2<0$. For the other $u$ in $[-2\pi,2\pi]$ outside $(-\pi,0)$ it is at most $\frac{\pi^2}{12}$. In the first case it is at most $\frac{\pi^2}{12}+m(s)$, $m(s)=\max_{0<y<\pi}[\frac s2\mathrm{Cl}_2(y)-\frac\pi4y]$. $\mathrm{Cl}_2$ is concave on $(0,\pi)$, so the maximum is at the point $y^*$ with $2\sin\frac{y^*}2=e^{-\pi/(2s)}$, and
\[
m(s)=\frac s2\int_0^{y^*}\log\frac{\sin(y^*/2)}{\sin(x/2)}\,dx\le\frac s2\int_0^{y^*}\log\frac{y^*}x\,dx=\frac s2\,y^*\le\frac\pi6\,s\,e^{-\pi/(2s)}
\]
($\sin(x/2)/x$ decreases; $\arcsin x\le\frac\pi3x$ on $[0,\frac12]$). So the left side, divided by $1+s^2$, is at most $\frac{\pi^2}{12(1+s^2)}+\frac\pi6\cdot\frac s{1+s^2}\,e^{-\pi/(2s)}$: for $1\le s\le1.2$ at most $0.41124+0.26180\cdot0.27010<0.4820$; for $1.2\le s\le2$ at most $0.3371+0.5236\cdot0.4919\cdot0.4560<0.455$; for $2\le s\le\lambda$ at most $0.1645+0.5236\cdot0.4\cdot0.6666<0.305$. For $|u|\ge2\pi$: $\re\Phi_1\le-\frac{u^2}2+\frac{\pi^2}{12}$ and $|s\,\im\Phi_1|\le\frac{\lambda V}2<2$, total at most $-u^2/4$; divided by $1+s^2$ this is negative, so the three bounds hold for all real $u$.
\end{proof}

\section{Laplace's method with a complex parameter}\label{sec:laplace}

\begin{lemma}\label{lem:laplace}
Let $\delta>0$, and let $\Psi$ and $\mathfrak a_0,\mathfrak a_1,\mathfrak a_2,\dots$ be continuous on $[-\delta,\delta]$ and analytic in a neighbourhood of $0$, with $\Psi(0)=\Psi'(0)=0$, $\Psi''(0)=-\beta\ne0$. Let $T$ be a set of complex $\tau\ne0$ and $\kappa>0$ such that $\re(\Psi(v)/\tau)\le-\kappa v^2/|\tau|$ for real $|v|\le\delta$ and $\tau\in T$. Let $A(v,\tau)$ be continuous in $v$ with $|A(v,\tau)-\sum_{k<K}\mathfrak a_k(v)\tau^k|\le C_K|\tau|^K$ for every $K$, $|v|\le\delta$, $\tau\in T$. Put $\chi(v)=\Psi(v)+\beta v^2/2=O(v^3)$, and for $j\ge0$
\[
c_j=\sum\ [v^p]\Bigl(\frac{\chi(v)^l\,\mathfrak a_k(v)}{l!}\Bigr)\,\frac{(p-1)!!}{\beta^{p/2}},
\]
the sum over $l,k\ge0$ and even $p\ge0$ with $p/2+k-l=j$; here $[v^p]$ is the coefficient of $v^p$ in the Taylor series at $0$ and $(-1)!!=1$, and the sum is finite, because $p\ge3l$ gives $l\le2j$, $k\le j$, $p\le6j$. Then for every $J\ge1$ and $\tau\in T$, $\tau\to0$,
\[
\int_{-\delta}^{\delta}A(v,\tau)\,e^{\Psi(v)/\tau}\,dv=\Bigl(\frac{2\pi\tau}\beta\Bigr)^{1/2}\Bigl(\sum_{j<J}c_j\tau^j+O(|\tau|^J)\Bigr),
\]
the root with positive real part; the constant in $O$ depends on $J$, $\delta$, $\kappa$, the $C_K$ and on bounds for $\Psi$ and the $\mathfrak a_k$.
\end{lemma}

In words: $c_j$ is the coefficient of $\tau^j$ in the formal Gaussian integral $\langle e^{\chi(v)/\tau}\sum_k\mathfrak a_k(v)\tau^k\rangle$ with $\langle v^p\rangle=(p-1)!!\,(\tau/\beta)^{p/2}$ for even $p$ and $0$ for odd $p$.

\begin{proof}
Letting $v\to0$ in the hypothesis: $\re(\beta/\tau)\ge2\kappa/|\tau|$, so $|\arg(\tau/\beta)|<\frac\pi2$, $|e^{-\beta v^2/(2\tau)}|\le e^{-\kappa v^2/|\tau|}$, and $\int_\R e^{-\beta v^2/(2\tau)}v^p\,dv=(2\pi\tau/\beta)^{1/2}(p-1)!!\,(\tau/\beta)^{p/2}$ for even $p$, $0$ for odd $p$. Let $\varrho=|\tau|^{2/5}$. The part $\varrho\le|v|\le\delta$ of the integral is $O(e^{-\kappa|\tau|^{-1/5}})$, and so is the part $|v|\ge\varrho$ of every Gaussian moment. For $|v|\le\varrho$: $|\chi(v)/\tau|\le C|\tau|^{1/5}$. Take $K=J$, $L_0=5J$, $P=2J+2L_0$. Then
\[
A\,e^{\chi/\tau}=\sum_{k<K}\sum_{l<L_0}\tau^{k-l}\,\frac{\mathfrak a_k(v)\chi(v)^l}{l!}+O(|\tau|^K)+O(|\tau|^{L_0/5}),
\]
and $\mathfrak a_k\chi^l/l!=\sum_{p<P}[v^p](\mathfrak a_k\chi^l/l!)\,v^p+O(|v|^P)$, where only $p\ge3l$ occurs. Integrated against $e^{-\beta v^2/(2\tau)}$, the term with $(k,l,p)$ gives $(2\pi\tau/\beta)^{1/2}[v^p](\mathfrak a_k\chi^l/l!)(p-1)!!\,\beta^{-p/2}\,\tau^{p/2+k-l}$ for even $p$ and $0$ for odd $p$; the exponent $p/2+k-l$ is an integer $\ge l/2+k\ge0$. The three remainders give $O(|\tau|^{K+1/2})$, $O(|\tau|^{L_0/5+1/2})$ and $O(|\tau|^{P/2+k-l+1/2})$ with $P/2-l\ge J$. Collecting the terms with $p/2+k-l=j<J$ gives the $c_j$ (all their terms have $l<L_0$, $k<K$, $p<P$), and the finitely many terms with $p/2+k-l\ge J$ are $O(|\tau|^{J+1/2})$.
\end{proof}

\section{The function near $q=1$ and $q=-1$}\label{sec:sector}

\subsection{The coefficients}
For $w_0\ne0,1$ put $y_0=w_0/(1-w_0)$, $\Phi''=-1-y_0/2$ and
\begin{multline}\label{eq:recipe}
S(X,\tau)=\frac1\tau\sum_{m\ge3}\frac{\mathrm{Li}_{2-m}(w_0)}2\,\frac{X^m}{m!}+\frac X2+\frac12\sum_{m\ge1}\mathrm{Li}_{1-m}(w_0)\,\frac{X^m}{m!}+\frac\tau8\\
+\sum_{k\ge1}\frac{B_{2k}(2\tau)^{2k-1}}{(2k)!}\sum_{m\ge0}\mathrm{Li}_{2-2k-m}(w_0)\,\frac{X^m}{m!}.
\end{multline}
With $X$ of the weight $\frac12$ and $\tau$ of the weight $1$ every term of $S$ has a positive weight, so $e^S$ is a formal series whose part of each weight is a polynomial in $X$ and $\tau^{\pm1}$. Let $c_j(w_0)$ be the coefficient of $\tau^j$ in $\langle e^{S(X,\tau)}\rangle$, where $\langle X^{2m}\rangle=(2m-1)!!\,(\tau/\Phi'')^m$ and $\langle X^{2m+1}\rangle=0$. All $\mathrm{Li}_{-k}(w_0)$, $k\ge0$, are polynomials in $y_0$ with integer coefficients ($\mathrm{Li}_0=y_0$, and $w\frac d{dw}$ acts on polynomials in $y=w/(1-w)$ by $y\mapsto y(1+y)$), so $c_j(w_0)\in\Q(y_0)$, and $c_0=1$. We define
\begin{equation}\label{eq:ab}
a_j=c_j(1/\varphi)\quad\bigl(y_0=\varphi,\ \Phi''=-(1+\tfrac\varphi2)\bigr),\qquad b_j=c_j(e^{i\pi/3})\quad\bigl(y_0=e^{2\pi i/3},\ \Phi''=-\tfrac{\sqrt3}2e^{i\pi/6}\bigr).
\end{equation}
So $a_j\in\Q(\sqrt5)$ and $b_j\in\Q(\sqrt{-3})$. The first values are
\[
a=1,\ -\frac{\sqrt5}{40},\ \frac{69}{3200},\ -\frac{1669\sqrt5}{384000},\ \frac{155187}{20480000},\dots;
\]
\[
b=1,\ -\frac{17\sqrt3}{216}\,i,\ -\frac{4321}{31104},\ \frac{16874869\sqrt3}{100776960}\,i,\ \frac{25218124997}{29023764480},\dots
\]

\subsection{The expansions}

\begin{proposition}\label{prop:sector}
For every $J\ge1$ there are $t_0,C>0$ such that for $\tau=t(1+i\sigma)$ with $0<t\le t_0$:
\begin{itemize}
\item[(a)] for $0\le\sigma\le\lambda$: $\ g_i(\tau)=e^{iV/(2\tau)}\,(2/\sqrt3)^{1/2}\bigl(\sum_{j<J}b_j\tau^j+\varepsilon\bigr)$, $|\varepsilon|\le C|\tau|^J$; here $|e^{iV/(2\tau)}|=\exp\bigl(\frac{\sigma V}{2t(1+\sigma^2)}\bigr)$;
\item[(b)] for $-\lambda\le\sigma\le0$: $\ |g_i(\tau)|\le C\,t^{-C}e^{V/(8t)}$;
\item[(c)] for $|\sigma|\le1$: $\ g_1(\tau)=e^{\pi^2/(20\tau)}\,(2/\sqrt5)^{1/2}\bigl(\sum_{j<J}a_j\tau^j+\varepsilon\bigr)$, $|\varepsilon|\le C|\tau|^J$;
\item[(d)] for $1\le|\sigma|\le\lambda$: $\ |g_1(\tau)|\le C\,t^{-C}e^{0.483/t}$; more precisely $|g_1(\tau)|\le C\,t^{-C}e^{0.482/t}$ for $1\le|\sigma|\le2$ and $|g_1(\tau)|\le C\,t^{-C}e^{0.305/t}$ for $2\le|\sigma|\le\lambda$.
\end{itemize}
\end{proposition}

\begin{proof}
\emph{A general bound.} In Lemma \ref{lem:integral} let $z=c\,e^{-\tau/2+iu}=e^{-t/2}c\,e^{iu'}$, $u'=u-t\sigma/2$. By Lemma \ref{lem:product} (b) with $K=1$ and (c), the integrand is $\exp\bigl((-\frac{u^2}2+\frac12\mathrm{Li}_2(z))/\tau\bigr)(1-z)^{-1/2}e^{R_1}$, with $|1-z|^{-1/2}\le2t^{-1/2}$ and $|e^{R_1}|\le C$. Further $|\mathrm{Li}_2(z)-\mathrm{Li}_2(c\,e^{iu'})|\le\sum_k(1-e^{-kt/2})/k^2\le t(1+\log(1/t))$, and $-\frac{u^2}2=-\frac{u'^2}2-\frac{u't\sigma}2-\frac{t^2\sigma^2}8$, with $|t\sigma/\tau|\le\lambda$. Since $|\tau|\ge t$, this gives
\begin{equation}\label{eq:star}
|g_c(\tau)|\le C\,t^{-C}\int_\R\exp\bigl(\re(\Phi_c(u')/\tau)+\lambda|u'|\bigr)\,du',\qquad\re\frac{\Phi_c}\tau=\frac{\re\Phi_c+\sigma\,\im\Phi_c}{t(1+\sigma^2)}.
\end{equation}
(b) follows from \eqref{eq:star} and Lemma \ref{lem:exponents} (b) with $s=-\sigma$ for $|u'|\le8$, and Lemma \ref{lem:exponents} (a) for $|u'|\ge8$, where $\re\Phi_i-s\,\im\Phi_i\le-\frac38(u'+\frac\pi6)^2+\frac{\lambda V}2\le-u'^2/8$. (d) follows in the same way from Lemma \ref{lem:exponents} (d).

\emph{The form used for} (a) \emph{and} (c). By \eqref{eq:shifted} and Lemma \ref{lem:product} (b), with $w=c\,e^{i\tilde u}$ and any $K$,
\[
g_c(\tau)=\frac1{\sqrt{2\pi\tau}}\int\mathcal A(\tilde u,\tau)\,e^{\Phi_c(\tilde u)/\tau}\,d\tilde u,
\]
\[
\mathcal A(\tilde u,\tau)=e^{\tau/8}\,\frac{e^{i\tilde u/2}}{(1-w)^{1/2}}\exp\Bigl(\sum_{k=1}^{K-1}\frac{B_{2k}(2\tau)^{2k-1}}{(2k)!}\mathrm{Li}_{2-2k}(w)+R_K(w,\tau)\Bigr),
\]
on every path on which $|w|\le1$, $w\ne1$, and to which the line $\R+i\tau/2$ can be moved; the integrand is analytic in $\tilde u$ where $|w|\le1$, $w\ne1$.

(a) Here $c=i$, the saddle is $\tilde u_0=-\frac\pi6$, $w_0=e^{i\pi/3}$, $\Phi_i(\tilde u_0)=\frac{iV}2$. With $\delta=\frac12$, replace the part of the line $\ell=\R+i\tau/2$ over $|\re\tilde u+\frac\pi6|\le\delta$ by the two vertical segments down to the real axis and the real interval $I=[-\frac\pi6-\delta,-\frac\pi6+\delta]$. On $I$ and on the segments, $|w|\le1$ and $\arg w\in[\frac\pi3-\delta,\frac\pi3+\delta]$, so $|1-w|\ge\frac12$, and by Lemma \ref{lem:product} (b) with $2K-1\ge J$, $\mathcal A(\tilde u,\tau)=\sum_{k<J}\mathfrak a_k(\tilde u)\tau^k+O(|\tau|^J)$ uniformly, with functions $\mathfrak a_k$ analytic near $\tilde u_0$ (products of $e^{i\tilde u/2}(1-w)^{-1/2}$ with polynomials in the $\mathrm{Li}_{2-2k}(w)$). On $I$, by Lemma \ref{lem:exponents} (a) and $\sigma\ge0$,
\[
\re\frac{\Phi_i(-\frac\pi6+v)-\frac{iV}2}\tau=\frac{\re\Phi_i+\sigma(\im\Phi_i-\frac V2)}{t(1+\sigma^2)}\le-\frac38\cdot\frac{v^2}{16\,t}\le-\frac3{128}\cdot\frac{v^2}{|\tau|},
\]
so the hypothesis of Lemma \ref{lem:laplace} holds with $\Psi(v)=\Phi_i(-\frac\pi6+v)-\frac{iV}2$, $\beta=-\Phi_i''(\tilde u_0)=\frac{\sqrt3}2e^{i\pi/6}$ and $\kappa=\frac3{128}$. It gives $\int_I=e^{iV/(2\tau)}(2\pi\tau/\beta)^{1/2}(\sum_{j<J}c_j\tau^j+O(|\tau|^J))$. On the two segments, $|\Phi_i(\tilde u)-\Phi_i(\re\tilde u)|\le Ct$, so the integrand is at most $C|e^{iV/(2\tau)}|e^{-3\delta^2/(128t)}$, on a length $t/2$. On the rest of $\ell$, the bound that led to \eqref{eq:star}, with Lemma \ref{lem:exponents} (a), gives at most $C\,t^{-C}|e^{iV/(2\tau)}|\exp\bigl(-\frac38(u'+\frac\pi6)^2/(16t)+\lambda|u'|\bigr)$ with $u'=\re\tilde u$, $|u'+\frac\pi6|\ge\delta$, and the integral of this is $O(t^{-C}e^{-c/t})\,|e^{iV/(2\tau)}|$ with a $c>0$. Finally $c_0=\mathfrak a_0(\tilde u_0)=e^{-i\pi/12}(e^{-i\pi/3})^{-1/2}=e^{i\pi/12}$, and $(2\pi\tau)^{-1/2}(2\pi\tau/\beta)^{1/2}=\beta^{-1/2}=(2/\sqrt3)^{1/2}e^{-i\pi/12}$ (the arguments of $\tau$ and of $\tau/\beta$ are in $(-\frac\pi2,\frac\pi2)$). So the statement holds with the coefficients $c_j/c_0$.

(c) Here $c=1$, and the whole line is moved to $\R+iL$ (the integrand is analytic for $|w|<1$ and tends to $0$ at both ends, uniformly in the strip). The saddle is $\tilde u_0=iL$, $w_0=1/\varphi$, $\Phi_1(iL)=A_0$. On the line $|w|=1/\varphi$ and $|1-w|\ge1-1/\varphi$, so Lemma \ref{lem:product} (b) applies. By Lemma \ref{lem:exponents} (c) with $s=-\sigma$: $\re((\Phi_1(v+iL)-A_0)/\tau)\le-0.14v^2/(2t)$ for $|v|\le1$, $\le-0.12/t$ for $1\le|v|\le3$ and $\le-v^2/(8t)$ beyond. Lemma \ref{lem:laplace} on $|v|\le0.2$ ($\Phi_1(iL+v)$ is analytic for $|v|<L$), with $\beta=1+\frac\varphi2$, gives $\int=e^{A_0/\tau}(2\pi\tau/\beta)^{1/2}(\sum_{j<J}c_j\tau^j+O(|\tau|^J))$, the rest is smaller by $e^{-c/t}$, and $c_0\beta^{-1/2}=\varphi^{-1/2}\varphi\,(1+\frac\varphi2)^{-1/2}=(2\varphi/(2+\varphi))^{1/2}=(2/\sqrt5)^{1/2}$.

\emph{That $c_j/c_0$ is the $c_j(w_0)$ of \eqref{eq:ab}.} Let $\tilde u=\tilde u_0+v$ and $X=iv$. A function of $w=w_0e^X$ has the Taylor series $F(w_0e^X)=\sum_m(w\frac d{dw})^mF(w_0)\,X^m/m!$. So $\Phi_c(\tilde u_0+v)-\Phi_c(\tilde u_0)=\Phi''v^2/2+\sum_{m\ge3}\frac12\mathrm{Li}_{2-m}(w_0)X^m/m!$ (the term $-\tilde u^2/2$ ends at the order $2$, and $(w\frac d{dw})^m\mathrm{Li}_2=\mathrm{Li}_{2-m}$), which is $-\beta v^2/2+\chi(v)$ with $\beta=-\Phi''$; $e^{i\tilde u/2}=e^{i\tilde u_0/2}e^{X/2}$; $(1-w)^{-1/2}=e^{\frac12\mathrm{Li}_1(w)}=(1-w_0)^{-1/2}\exp(\frac12\sum_{m\ge1}\mathrm{Li}_{1-m}(w_0)X^m/m!)$; and $\mathrm{Li}_{2-2k}(w_0e^X)=\sum_m\mathrm{Li}_{2-2k-m}(w_0)X^m/m!$. Hence $e^{\chi(v)/\tau}\sum_k\mathfrak a_k(v)\tau^k=c_0\,e^{S(X,\tau)}$ as formal series, with $c_0=e^{i\tilde u_0/2}(1-w_0)^{-1/2}$, and $\langle v^{2m}\rangle=(2m-1)!!(\tau/\beta)^m$ becomes $\langle X^{2m}\rangle=(-1)^m(2m-1)!!(\tau/\beta)^m=(2m-1)!!(\tau/\Phi'')^m$.
\end{proof}

\begin{corollary}[the two sums on the radius]\label{cor:radius}
For every $J\ge1$, as $t\to0+$:
\begin{align*}
\sum_{n\ge0}(-1)^n\,\NOE(n)\,e^{-nt}&=(2/\sqrt3)^{1/2}\,\re\Bigl[(1+i)\,e^{iV/(2t)}\sum_{j<J}b_jt^j\Bigr]+O(t^J),\\
\sum_{n\ge0}\NOE(n)\,e^{-nt}&=(2/\sqrt5)^{1/2}\,e^{\pi^2/(20t)}\Bigl(\sum_{j<J}a_jt^j+O(t^J)\Bigr).
\end{align*}
In particular $\sum_n(-1)^n\NOE(n)e^{-nt}=2\cdot3^{-1/4}\cos\bigl(\frac V{2t}+\frac\pi4\bigr)+O(t)$.
\end{corollary}

\begin{proof}
Proposition \ref{prop:sector} at $\sigma=0$; by \eqref{eq:split}, $\Oc(-e^{-t})=\re[(1+i)g_i(t)]$, and $(2/\sqrt3)^{1/2}\sqrt2=2\cdot3^{-1/4}$.
\end{proof}

So the alternating sum of the $\NOE(n)$ with the weights $e^{-nt}$ is bounded and oscillates with the frequency $V/2$ in $1/t$, although the sum without signs is of the size $e^{\pi^2/(20t)}$.

\section{The Bessel terms}\label{sec:bessel}

For complex $A$, $n\ge1$ and $j\ge0$ let
\begin{align*}
\Bt_j(A,n)&=\Bigl(\frac An\Bigr)^{(j+1)/2}I_{j+1}\bigl(2\sqrt{An}\bigr)=\sum_{m\ge0}\frac{A^{m+j+1}\,n^m}{m!\,(m+j+1)!},\\
\Bh_j(A,n)&=\Bigl(\frac An\Bigr)^{(2j+1)/4}I_{-j-1/2}\bigl(2\sqrt{An}\bigr)=\sum_{m\ge0}\frac{A^m\,n^{m-j-1/2}}{m!\,\Gamma(m-j+\frac12)} .
\end{align*}

\begin{lemma}\label{lem:bessel}
Let $j\ge0$.
\begin{itemize}
\item[(a)] For every complex $A$ and $n\ge1$,
\[
\frac1{2\pi i}\int_He^{A/\tau+n\tau}\,\tau^j\,d\tau=\Bt_j(A,n),\qquad\frac1{2\pi i}\int_He^{A/\tau+n\tau}\,\tau^{j-1/2}\,d\tau=\Bh_j(A,n),
\]
for every contour $H$ from $-\infty$ to $-\infty$ once around $0$ in the positive sense that does not cross the negative real axis and on which the integral converges absolutely.
\item[(b)] Let $t=t_n$ and $\Gamma^+$ the segment from $t$ to $t(1+i\lambda)$. Then
\[
\frac1{2\pi i}\int_{\Gamma^+}e^{A_1/\tau+n\tau}\tau^j\,d\tau=\Bt_j(A_1,n)+O\bigl(e^{0.7421\sqrt{Vn}}\bigr),
\]
\[
\frac1{2\pi i}\int_{\Gamma^+}e^{A_1/\tau+n\tau}\tau^{j-1/2}\,d\tau=\Bh_j(A_1,n)+O\bigl(e^{0.7422\sqrt{Vn}}\bigr).
\]
\item[(c)] Let $t_1=\pi/(20n)^{1/2}$ and $\Gamma_1$ the segment from $t_1(1-i)$ to $t_1(1+i)$. Then
\[
\frac1{2\pi i}\int_{\Gamma_1}e^{A_0/\tau+n\tau}\tau^j\,d\tau=\Bt_j(A_0,n)+O\bigl(e^{1.0538\sqrt n}\bigr).
\]
\item[(d)] $\Bh_0(A,n)=\cosh(2\sqrt{An})/\sqrt{\pi n}$, and for every $j$
\[
\Bh_j(A,n)-\Bigl(\frac An\Bigr)^{(2j+1)/4}I_{j+1/2}\bigl(2\sqrt{An}\bigr)=\frac2\pi(-1)^j\Bigl(\frac An\Bigr)^{(2j+1)/4}K_{j+1/2}\bigl(2\sqrt{An}\bigr),
\]
which at $A=A_1$ is $O(e^{-\sqrt{Vn}})$ for fixed $j$.
\end{itemize}
\end{lemma}

So every $\Bh_j(A,n)$ is an elementary function of $\sqrt n$: $I_{-j-1/2}(x)$ is $e^x$ and $e^{-x}$ times polynomials in $1/x$, divided by $\sqrt x$.

\begin{proof}
(a) Expand $e^{A/\tau}=\sum_mA^m\tau^{-m}/m!$ (uniformly convergent on $H$, with the sum of the absolute values integrable against $|e^{n\tau}\tau^j|$) and use Hankel's formula $\frac1{2\pi i}\int_He^{n\tau}\tau^{-s}d\tau=n^{s-1}/\Gamma(s)$ for real $s$, which is $0$ for integers $s\le0$. With $s=m-j$ the terms with $m\ge j+1$ give $A^mn^{m-j-1}/(m!\,(m-j-1)!)$, and with $s=m-j+\frac12$ all terms give $A^mn^{m-j-1/2}/(m!\,\Gamma(m-j+\frac12))$; the series of $I_{-\nu}(x)$ is $\sum_m(x/2)^{2m-\nu}/(m!\,\Gamma(m-\nu+1))$.

(b) $\re(A_1/\tau)=\frac V2\im\tau/|\tau|^2$. Complete $\Gamma^+$ to a contour $H$ by the ray $\im\tau=-t$ from $-\infty-it$ to $t-it$, the segment from $t-it$ to $t$, and the ray $\im\tau=\lambda t$ from $t+i\lambda t$ to $-\infty+i\lambda t$; it does not cross the negative real axis. On the first two pieces $\im\tau\le0$, so $|e^{A_1/\tau}|\le1$, $|e^{n\tau}|\le e^{n\re\tau}$, and their integrals are at most $Ce^{nt}$. On the last ray, $\tau=x+i\lambda t$ with $x\le t$, the exponent is $E(x)=nx+\frac V2\lambda t/(x^2+\lambda^2t^2)$; $E'(x)\ge n-V\lambda t\,x/(\lambda t)^4\ge n-V/(\lambda^3t^2)=n(1-4/\lambda^3)\ge n/2$, so $E(x)\le E(t)-\frac n2(t-x)$, and the integral is at most $Ce^{E(t)}$ with $E(t)=nt+\frac{V\lambda}{32t}=\frac V{4t}(1+\frac\lambda8)=0.74206\sqrt{Vn}$. For the second integral, $|\tau|\ge t$ on $H$, so $|\tau^{j-1/2}|\le t^{-1/2}|\tau|^j$, and the same bounds give $O(t^{-1/2}e^{0.74206\sqrt{Vn}})$.

(c) $\re(A_0/\tau)=A_0\re\tau/|\tau|^2$. Complete $\Gamma_1$ by the rays $\im\tau=\pm t_1$, $\re\tau\le t_1$. On them the exponent is $nx+A_0x/(x^2+t_1^2)$, which is at most $nx$ for $x\le0$ and increasing on $[0,t_1]$ with the derivative $\ge n$; so the integrals are at most $Ce^{nt_1+A_0/(2t_1)}=Ce^{(3/2)nt_1}$, and $\frac32nt_1=\frac{3\pi}{4\sqrt5}\sqrt n=1.05372\sqrt n$.

(d) $I_{-1/2}(x)=(2/(\pi x))^{1/2}\cosh x$ and $I_{-\nu}-I_\nu=\frac2\pi\sin(\nu\pi)K_\nu$, with $K_\nu(x)=O(|x|^{-1/2}e^{-\re x})$ and $\re2\sqrt{A_1n}=\sqrt{Vn}$.
\end{proof}

\section{The coefficients $\NOE(n)$}\label{sec:OE}

Let $M^*(n)$ and $W^*(n)$ be the parts of Cauchy's integral for $\NOE(n)$ on the circle $|q|=e^{-t_n}$ over the arcs within the angle $\lambda t_n=1.95\,n^{-1/2}$ of $q=1$ and of $q=-1$:
\[
M^*(n)=\frac1{2\pi}\int_{|\theta|\le\lambda t_n}\Oc(e^{-t_n+i\theta})\,e^{n(t_n-i\theta)}\,d\theta,
\]
\[
(-1)^nW^*(n)=\frac1{2\pi}\int_{|\theta-\pi|\le\lambda t_n}\Oc(e^{-t_n+i\theta})\,e^{n(t_n-i\theta)}\,d\theta .
\]

\begin{theorem}[the parity term]\label{thm:parity}
\textup{(a)} $\NOE(n)=M^*(n)+(-1)^nW^*(n)+O(e^{0.912\sqrt n})$, and $0.912<\sqrt V=1.00744$.

\textup{(b)} For every $J\ge1$, as $n\to\infty$,
\[
\NOE(n)=M^*(n)+(-1)^n\,\re\Bigl[(1+i)\,(2/\sqrt3)^{1/2}\sum_{j<J}b_j\,\Bt_j(A_1,n)\Bigr]+O\bigl(n^{-3/4-J/2}\,e^{\sqrt{Vn}}\bigr).
\]
\textup{(c)} In particular
\[
\NOE(n)=M^*(n)+(-1)^n\,C_0\,n^{-3/4}\,e^{\sqrt{Vn}}\Bigl[\cos\Bigl(\sqrt{Vn}+\frac{3\pi}8\Bigr)+O(n^{-1/2})\Bigr].
\]
\end{theorem}

\begin{proof}
Let $t=t_n$, so that $nt^2=V/4$ and $nt=V/(4t)=\sqrt{Vn}/2$. Cauchy's formula on $|q|=e^{-t}$: $\NOE(n)=\frac1{2\pi}\int_{-\pi}^\pi\Oc(e^{-t+i\theta})e^{n(t-i\theta)}d\theta$.

\emph{The rest of the circle.} For $\lambda t\le|\theta|\le\pi-\lambda t$, by Lemma \ref{lem:circle} (c), the integrand is at most $2t^{-1/2}\exp(nt+\frac{\pi^2}{48t}+Ct^{-1/2}\log(1/t))$, and $nt+\frac{\pi^2}{48t}=(\frac12+\frac{\pi^2}{24V})\sqrt{Vn}=0.91192\sqrt n$. So this part is $O(e^{0.912\sqrt n})$, which is (a).

\emph{The arc at $q=-1$.} Put $\theta=\pi+\theta'$, $|\theta'|\le\lambda t$, and $\tau=t-i\theta'=t(1+i\sigma)$. Then $e^{-t+i\theta}=-e^{-\tau}$ and $e^{n(t-i\theta)}=(-1)^ne^{n\tau}$, so by \eqref{eq:split}
\[
W^*(n)=\re\bigl[(1+i)\,\mathcal J\bigr],\qquad\mathcal J=\frac1{2\pi i}\int g_i(\tau)\,e^{n\tau}\,d\tau
\]
over the segment from $t(1-i\lambda)$ to $t(1+i\lambda)$, because the term with $g_{-i}(\tau)=\overline{g_i(\bar\tau)}$ is the complex conjugate of the term with $g_i$ after $\sigma\to-\sigma$. For $\sigma\le0$, by Proposition \ref{prop:sector} (b), the integrand is at most $Ct^{-C}e^{nt+V/(8t)}=Ct^{-C}e^{0.75\sqrt{Vn}}$. On $\Gamma^+$ ($\sigma\ge0$), by Proposition \ref{prop:sector} (a),
\[
g_i(\tau)\,e^{n\tau}=(2/\sqrt3)^{1/2}\,e^{A_1/\tau+n\tau}\Bigl(\sum_{j<J}b_j\tau^j+\varepsilon\Bigr),
\]
\[
e^{A_1/\tau+n\tau}=e^{\frac V{4t}h(\sigma)},\qquad h(\sigma)=1+i\sigma+\frac2{\sigma-i},
\]
since $n\tau=\frac V{4t}(1+i\sigma)$ and $\frac{iV}{2\tau}=\frac V{4t}\cdot\frac{2i}{1+i\sigma}$. Here $\re h(\sigma)=2-\frac{(1-\sigma)^2}{1+\sigma^2}\le2-\frac{(1-\sigma)^2}{16}$. So $|e^{A_1/\tau+n\tau}|\le e^{V/(2t)}e^{-\frac V{64t}(1-\sigma)^2}$, and with $|\varepsilon|\le Ct^J$ the term with $\varepsilon$ contributes at most $Ct^{J+1}e^{V/(2t)}\int e^{-\frac V{64t}(1-\sigma)^2}d\sigma=O(t^{J+3/2}e^{V/(2t)})=O(n^{-3/4-J/2}e^{\sqrt{Vn}})$. The other terms are given by Lemma \ref{lem:bessel} (b). So
\[
(1+i)\,\mathcal J=(1+i)\,(2/\sqrt3)^{1/2}\sum_{j<J}b_j\,\Bt_j(A_1,n)+O\bigl(n^{-3/4-J/2}e^{\sqrt{Vn}}\bigr),
\]
the exponentially smaller terms $e^{0.75\sqrt{Vn}}$, $e^{0.7421\sqrt{Vn}}$ and $e^{0.912\sqrt n}=e^{0.9053\sqrt{Vn}}$ being absorbed. This is (b).

(c) $2\sqrt{A_1n}=\sqrt{Vn}\,(1+i)$ and $I_1(x)=e^x(2\pi x)^{-1/2}(1+O(1/x))$, so $(1+i)(2/\sqrt3)^{1/2}\Bt_0(A_1,n)=C_0\,n^{-3/4}e^{\sqrt{Vn}}e^{i(\sqrt{Vn}+3\pi/8)}(1+O(n^{-1/2}))$: the modulus is $(2/\sqrt3)^{1/2}\sqrt2\,(\frac V{2n})^{1/2}(2\pi)^{-1/2}(2Vn)^{-1/4}=C_0n^{-3/4}$, and the phase is $\frac\pi4+\frac\pi4-\frac\pi8$.
\end{proof}

\begin{theorem}[the arc at $q=1$]\label{thm:arc}
For every $J\ge1$, as $n\to\infty$,
\[
M^*(n)=(2/\sqrt5)^{1/2}\sum_{j<J}a_j\,\Bt_j(A_0,n)+O\bigl(n^{-3/4-J/2}\,e^{\pi\sqrt{n/5}}\bigr).
\]
In particular $M^*(n)=\dfrac{e^{\pi\sqrt{n/5}}}{2\sqrt5\,n^{3/4}}\bigl(1+O(n^{-1/2})\bigr)$, and $M^*(n)=\NOE(n)\bigl(1+O(e^{-0.39\sqrt n})\bigr)$.
\end{theorem}

\begin{proof}
$M^*(n)=\frac1{2\pi i}\int_\Gamma g_1(\tau)e^{n\tau}d\tau$ over the segment $\Gamma$ from $t_n(1-i\lambda)$ to $t_n(1+i\lambda)$. Let $t_1=\pi/(20n)^{1/2}$, so that $nt_1=A_0/t_1=\frac\pi{2\sqrt5}\sqrt n$, and $t_1>t_n$. Since $g_1$ is analytic in $\re\tau>0$, $\Gamma$ may be replaced by the path from $t_n(1-i\lambda)$ along the ray $\sigma=-\lambda$ to $t_1(1-i\lambda)$, then along $\re\tau=t_1$ to $t_1(1+i\lambda)$, and back along the ray $\sigma=\lambda$.

On the two rays, Lemma \ref{lem:circle} (c) applies with $t=\re\tau\in[t_n,t_1]$ and $|\theta|=\lambda t$: $|g_1(\tau)e^{n\tau}|\le\exp(n\re\tau+\frac{\pi^2}{48\re\tau}+Cn^{1/4}\log n)$. The exponent is convex in $\re\tau$; at $t_n$ it is $0.912\sqrt n$ and at $t_1$ it is $(0.7025+0.2927)\sqrt n<\sqrt n$. On $\re\tau=t_1$ with $1\le|\sigma|\le\lambda$, by Proposition \ref{prop:sector} (d), $|g_1(\tau)e^{n\tau}|\le Ct_1^{-C}\exp(nt_1+0.483/t_1)\le Ct_1^{-C}e^{1.3901\sqrt n}$, and $\pi/\sqrt5=1.4050$.

On $\Gamma_1$ ($\re\tau=t_1$, $|\sigma|\le1$), by Proposition \ref{prop:sector} (c),
\[
g_1(\tau)\,e^{n\tau}=(2/\sqrt5)^{1/2}\,e^{A_0/\tau+n\tau}\Bigl(\sum_{j<J}a_j\tau^j+\varepsilon\Bigr),
\]
\[
e^{A_0/\tau+n\tau}=e^{\frac{A_0}{t_1}h_1(\sigma)},\qquad h_1(\sigma)=1+i\sigma+\frac1{1+i\sigma},
\]
with $\re h_1=2-\frac{\sigma^2}{1+\sigma^2}\le2-\frac{\sigma^2}2$. So the term with $\varepsilon$ is $O(t_1^{J+3/2}e^{2A_0/t_1})=O(n^{-3/4-J/2}e^{\pi\sqrt{n/5}})$, since $2A_0/t_1=\pi\sqrt{n/5}$. The other terms are given by Lemma \ref{lem:bessel} (c), and $1.3901$ and $1.0538$ are below $\pi/\sqrt5$. For $J=1$: $2\sqrt{A_0n}=\pi\sqrt{n/5}$, and $(2/\sqrt5)^{1/2}(A_0/n)^{1/2}(2\pi)^{-1/2}(\pi\sqrt{n/5})^{-1/2}=\frac1{2\sqrt5}n^{-3/4}$. The last statement follows with Theorem \ref{thm:parity} (c): $\sqrt V-\pi/\sqrt5<-0.39$.
\end{proof}

The leading term of $M^*(n)$, and so of $\NOE(n)$, is Jang's theorem \cite{J}; the proof here is another one.

\begin{remark}\label{rem:Mstar}
(i) \emph{What $M^*$ is.} For any other bounded $\lambda'\ge\lambda$ in the definition, $M^*$ changes by $O(e^{0.912\sqrt n})$, by Lemma \ref{lem:circle} (c). So Theorem \ref{thm:parity} separates the two points $q=1$ and $q=-1$ on the circle, and it gives the contribution of $q=-1$ to every order. It does not give $\NOE(n)$ in closed terms: by Theorem \ref{thm:arc} the first $J$ Bessel terms represent $M^*(n)$ with a relative error $O(n^{-J/2})$, which is far above the parity term, of the relative size $e^{-0.39\sqrt n}$. To replace $M^*(n)$ by the series one must cut it after a number of terms that grows with $n$, with a bound that is explicit in $J$; see Section \ref{sec:beyond}.

(ii) \emph{The ends of the arc.} $W^*(n)$ itself, the integral over the arc at $q=-1$ with its sharp ends, does not have the expansion to every order: the end $\sigma=\lambda$ of the arc contributes terms of the relative size $e^{-0.26\sqrt n}$ (Lemma \ref{lem:bessel} (b): $0.7421$ against $1$). In $\NOE(n)-M^*(n)$ these terms are cancelled by the neighbouring piece of the circle. So the statement to every order is about $\NOE(n)-M^*(n)$, not about $W^*(n)$.
\end{remark}

\section{The coefficients of $\theta_4\cdot\Oc$}\label{sec:theta}

Let $\theta_3(q)=\sum_{k\in\Z}q^{k^2}$, $\theta_4(q)=\sum_{k\in\Z}(-1)^kq^{k^2}=\theta_3(-q)$, and
\[
\theta_4(q)\,\Oc(q)=\sum_{n\ge0}c(n)\,q^n,\qquad c(n)=\sum_{k\in\Z}(-1)^k\,\NOE(n-k^2),
\]
with $\NOE(m)=0$ for $m<0$; the first values are $c(n)=1,-1,-2,2,-2,4,-3,5,-5,3,\dots$

\begin{lemma}\label{lem:theta}
For $\re\tau>0$:
\[
\theta_3(e^{-\tau})=\Bigl(\frac\pi\tau\Bigr)^{1/2}\sum_{k\in\Z}e^{-\pi^2k^2/\tau},\qquad\theta_4(e^{-\tau})=\Bigl(\frac\pi\tau\Bigr)^{1/2}\sum_{k\in\Z}e^{-\pi^2(k+\frac12)^2/\tau}.
\]
Hence, with $y=\re(1/\tau)\ge1$: $\theta_3(e^{-\tau})=(\pi/\tau)^{1/2}(1+\vartheta)$ with $|\vartheta|\le3e^{-\pi^2y}$, and $|\theta_4(e^{-\tau})|\le3\,|\pi/\tau|^{1/2}e^{-\pi^2y/4}$. For $\tau=t(1+i\sigma)$, $y=1/(t(1+\sigma^2))$.
\end{lemma}

\begin{proof}
Poisson's summation formula for the Gaussians $e^{-\tau x^2}$ and $e^{-\tau x^2+\pi ix}$ (Jacobi's transformation). The bounds: $\sum_{k\ge1}2e^{-\pi^2k^2y}\le3e^{-\pi^2y}$ and $\sum_ke^{-\pi^2(k+\frac12)^2y}\le3e^{-\pi^2y/4}$ for $y\ge1$.
\end{proof}

\begin{theorem}\label{thm:theta}
For every $J\ge1$, as $n\to\infty$,
\[
c(n)=(-1)^n\sqrt\pi\;\re\Bigl[(1+i)\,(2/\sqrt3)^{1/2}\sum_{j<J}b_j\,\Bh_j(A_1,n)\Bigr]+O\bigl(n^{-(J+1)/2}\,e^{\sqrt{Vn}}\bigr).
\]
In particular
\[
c(n)=(-1)^n\,3^{-1/4}\,n^{-1/2}\,e^{\sqrt{Vn}}\Bigl[\cos\Bigl(\sqrt{Vn}+\frac\pi4\Bigr)+O(n^{-1/2})\Bigr].
\]
\end{theorem}

\begin{proof}
Let $t=t_n$. By Cauchy's formula on $|q|=e^{-t}$, $c(n)=\frac1{2\pi}\int_{-\pi}^\pi\theta_4(q)\Oc(q)e^{n(t-i\theta)}d\theta$, $q=e^{-t+i\theta}$. The circle is cut as before.

\emph{The rest of the circle.} $|\theta_4(q)|\le\theta_3(e^{-t})\le1+(\pi/t)^{1/2}$, and by Lemma \ref{lem:circle} (c) this part is $O(e^{0.912\sqrt n})=O(e^{0.9053\sqrt{Vn}})$.

\emph{The arc at $q=1$.} Here $q=e^{-\tau}$, $|\sigma|\le\lambda$, and the integrand is $\theta_4(e^{-\tau})g_1(\tau)e^{n\tau}$. By Lemma \ref{lem:theta}, $|\theta_4(e^{-\tau})|\le Ct^{-1/2}\exp(-\frac{\pi^2}{4t(1+\sigma^2)})$. For $|\sigma|\le1$: $|g_1(\tau)|\le C\exp(\frac{A_0}{t(1+\sigma^2)})$ by Proposition \ref{prop:sector} (c), and $A_0=\frac{\pi^2}{20}<\frac{\pi^2}4$, so $|\theta_4g_1|\le Ct^{-1/2}$. For $1\le|\sigma|\le2$: $|g_1(\tau)|\le Ct^{-C}e^{0.482/t}$ by Proposition \ref{prop:sector} (d), $\frac1{1+\sigma^2}\ge\frac15$ and $\frac{\pi^2}{20}=0.4935>0.482$, so $|\theta_4g_1|\le Ct^{-C}$. For $2\le|\sigma|\le\lambda$: $|g_1(\tau)|\le Ct^{-C}e^{0.305/t}$, $\frac1{1+\sigma^2}\ge\frac1{16}$, $\frac{\pi^2}{64}=0.1542$, so $|\theta_4g_1|\le Ct^{-C}e^{0.151/t}$. With $|e^{n\tau}|=e^{V/(4t)}$ and $\frac V4+0.151<0.4048$, the arc at $q=1$ contributes $O(t^{-C}e^{0.4048/t})=O(t^{-C}e^{0.798\sqrt{Vn}})$. The main term of $\NOE(n)$ is gone: $\theta_4$ is of the size $e^{-\pi^2/(4t)}$ where $\Oc$ is of the size $e^{\pi^2/(20t)}$.

\emph{The arc at $q=-1$.} Here $q=-e^{-\tau}$, $\theta_4(q)=\theta_3(e^{-\tau})$, and as in the proof of Theorem \ref{thm:parity} this part is $(-1)^n\re[(1+i)\mathcal J_\theta]$ with $\mathcal J_\theta=\frac1{2\pi i}\int\theta_3(e^{-\tau})g_i(\tau)e^{n\tau}d\tau$ over the segment from $t(1-i\lambda)$ to $t(1+i\lambda)$ ($\theta_3(e^{-\bar\tau})$ is the conjugate of $\theta_3(e^{-\tau})$, so the term with $g_{-i}$ is again the conjugate of the term with $g_i$). For $\sigma\le0$: $|\theta_3|\le Ct^{-1/2}$ and $|g_i|\le Ct^{-C}e^{V/(8t)}$, which gives $O(t^{-C}e^{0.75\sqrt{Vn}})$. On $\Gamma^+$: $\theta_3(e^{-\tau})=(\pi/\tau)^{1/2}(1+\vartheta)$ with $|\vartheta|\le3e^{-\pi^2/(16t)}$ (Lemma \ref{lem:theta}, $y\ge1/(16t)$), and by Proposition \ref{prop:sector} (a)
\[
\theta_3(e^{-\tau})\,g_i(\tau)\,e^{n\tau}=\sqrt\pi\,(2/\sqrt3)^{1/2}\,e^{A_1/\tau+n\tau}\,\tau^{-1/2}\Bigl(\sum_{j<J}b_j\tau^j+\varepsilon\Bigr)(1+\vartheta),\qquad|\varepsilon|\le Ct^J .
\]
As before $|e^{A_1/\tau+n\tau}|\le e^{V/(2t)}e^{-\frac V{64t}(1-\sigma)^2}$. The term with $\varepsilon$ contributes at most $Ct^{J-1/2}\,t\,e^{V/(2t)}\int e^{-\frac V{64t}(1-\sigma)^2}d\sigma=O(t^{J+1}e^{V/(2t)})=O(n^{-(J+1)/2}e^{\sqrt{Vn}})$; the terms with $\vartheta$ are smaller than $e^{V/(2t)}$ by $e^{-\pi^2/(16t)}$; and the others are given by Lemma \ref{lem:bessel} (b). All exponentially smaller terms ($0.9053$, $0.798$, $0.75$, $0.7422$ in units of $\sqrt{Vn}$) are absorbed.

\emph{$J=1$.} By Lemma \ref{lem:bessel} (d), $\sqrt\pi\,(2/\sqrt3)^{1/2}\re[(1+i)\cosh(\sqrt{Vn}(1+i))]/\sqrt{\pi n}=(2/\sqrt3)^{1/2}n^{-1/2}\bigl(\frac12e^{\sqrt{Vn}}\re[(1+i)e^{i\sqrt{Vn}}]+O(e^{-\sqrt{Vn}})\bigr)$, and $\re[(1+i)e^{ix}]=\sqrt2\cos(x+\frac\pi4)$, $(2/\sqrt3)^{1/2}/\sqrt2=3^{-1/4}$.
\end{proof}

\begin{corollary}\label{cor:rate}
\textup{(a)} $\displaystyle\limsup_{n\to\infty}\frac{\log|c(n)|}{\sqrt n}=\sqrt V=\bigl(\mathrm{Cl}_2(\pi/3)\bigr)^{1/2}$: the square root of the volume of the regular ideal tetrahedron is the exponential rate of growth of the integer sequence $c(n)$.

\textup{(b)} $(-1)^nc(n)$ changes its sign infinitely often, with the frequency $\sqrt V/(2\pi)$ in $\sqrt n$.
\end{corollary}

\begin{proof}
Let $x_n=\sqrt{Vn}+\frac\pi4$. Then $x_{n+1}-x_n\to0$ and $x_n\to\infty$, so for every interval of length $1$ far enough out some $x_n$ lies in it; in particular there are infinitely many $n$ with $\cos x_n\ge\frac12$ and infinitely many with $\cos x_n\le-\frac12$. By Theorem \ref{thm:theta} with $J=1$, $\log|c(n)|/\sqrt n\le\sqrt V+o(1)$ for all $n$ and $\ge\sqrt V-o(1)$ for these $n$; and $(-1)^nc(n)$ is positive for the first kind and negative for the second, for large $n$. The sign of $\cos x_n$ changes when $\sqrt{Vn}$ grows by $\pi$.
\end{proof}

\subsection{Ramanujan's function $P$}
Let
\[
v_1(q)=\sum_{m\ge0}\frac{q^{m(m+1)/2}}{(-q^2;q^2)_m}=\sum_nV_1(n)q^n,\qquad P(q)=\sum_{n\ge1}\frac{(-1)^{n-1}q^{2n^2}}{(-q;q^2)_{2n}}=\sum_np(n)q^n .
\]
We quote two results.
\begin{itemize}
\item[(L1)] $\theta_4(q)\,\Oc(q)=v_1(-q)-2P(q)$, that is $c(n)=(-1)^nV_1(n)-2p(n)$: half of the sum of the identities (1.10) and (1.11) of \cite{A}, which are Ramanujan's and are proved there.
\item[(L2)] $|V_1(n)|\le Ce^{c'\sqrt n}$ with a $c'<\sqrt V$: by \cite[Theorem 1.3]{FMRS}, which gives the main term of $V_1(n)$, which is of the size $e^{(\sqrt V/2)\sqrt n}$.
\end{itemize}

\begin{corollary}\label{cor:P}
Given \textup{(L1)} and \textup{(L2)}: for every $J\ge1$,
\[
-2\,p(n)=(-1)^n\sqrt\pi\;\re\Bigl[(1+i)\,(2/\sqrt3)^{1/2}\sum_{j<J}b_j\,\Bh_j(A_1,n)\Bigr]+O\bigl(n^{-(J+1)/2}\,e^{\sqrt{Vn}}\bigr).
\]
\end{corollary}

\begin{proof}
$-2p(n)=c(n)-(-1)^nV_1(n)$ by (L1), and the last term is absorbed by (L2).
\end{proof}

So $c(n)$ and $-2p(n)$ have the same expansion to every order; their difference is $(-1)^nV_1(n)$, the sequence of \cite{FMRS}, whose rate $\sqrt V/2$ is that of the roots of unity of order $4$.

\section{Beyond: the series in the place of the arc integral, and the literature}\label{sec:beyond}

\subsection{The sharper statement}
Theorem \ref{thm:parity} keeps the arc integral $M^*(n)$. The statement that one would like to have is the one with the two series: let
\[
M_J(n)=(2/\sqrt5)^{1/2}\sum_{j<J}a_j\,\Bt_j(A_0,n),\qquad W_J(n)=\re\Bigl[(1+i)\,(2/\sqrt3)^{1/2}\sum_{j<J}b_j\,\Bt_j(A_1,n)\Bigr].
\]
For fixed $J$ the error of $M_J$ is above the parity term (Remark \ref{rem:Mstar}). The coefficients grow factorially ($a_{j+1}/a_j\approx-j/3.95$ and $|b_{j+1}/b_j|\approx0.986\,j$, numerically), so the series must be cut at a number of terms that grows with $n$, and one needs bounds for the remainders in Proposition \ref{prop:sector} that are explicit in $J$. This has been carried out in the notes of the project (see Section \ref{sec:comp}; addenda v210 to v232 of the repository), with the following result, which we state without proof.

\medskip
\noindent\textbf{Statement} (proved in the repository, with certified numerical estimates at some steps; not proved in this paper). \emph{With $J=J(n)=\lfloor\sqrt n/2\rfloor$, as $n\to\infty$,
\[
\NOE(n)=M_J(n)+(-1)^nW_J(n)+F_4(n)+O\bigl(n^{-5/4}\,e^{(\sqrt V/2)\sqrt n}\bigr),
\]
where $F_4(n)=2\,\re\bigl\{i^{-n}\bigl[i\,a_+\,\Bt_0(\tfrac{iV}8,n)+a_-\,\Bt_0(-\tfrac{iV}8,n)\bigr]\bigr\}$, $a_\pm=(3(2\pm\sqrt3))^{-1/4}$, is the contribution of the points $q=\pm i$, of the size $n^{-3/4}e^{(\sqrt V/2)\sqrt n}$.}

\medskip
So the difference $\NOE(n)-M_J(n)-(-1)^nW_J(n)$ is $F_4(n)$ up to a smaller term, of the size $n^{-3/4}e^{(\sqrt V/2)\sqrt n}$ with $\sqrt V/2=0.5037$. In computations at $14$ values of $n$ from $400$ to $6403$, $|\NOE(n)-M_J(n)-(-1)^nW_J(n)-F_4(n)|\le3.3\,n^{-5/4}e^{(\sqrt V/2)\sqrt n}$. (The last column of Table \ref{tab:A} is not this difference: it is formed with the two arc integrals and contains the contributions of the ends of the arcs, Remark \ref{rem:Mstar} (ii), which are larger.) A paper with the proof is planned. The numbers $\gamma^\pm=a_\pm/2$ and the exponents $\pm iV/8$ are those of the theorem of Folsom, Males, Rolen and Storzer for $v_1$ at $q=\pm i$ \cite[Theorem 1.2]{FMRS}.

\subsection{The literature}
We say what the sources contain; the statements about printed pages were read from the page images.

\emph{Andrews} \cite{A} defines $\NOE(n)$ on p.~55 and gives the generating function as (1.1). The two identities of Ramanujan that we use are (1.10) and (1.11) there; half of their sum is (L1) of Section \ref{sec:theta}. (The same sum is stated in terms of coefficients as Theorem 4 of \cite{A}; as printed, the last term of that theorem has the wrong sign.) The paper contains no asymptotics.

\emph{Jang} \cite[Theorem 1.1]{J} proves \eqref{eq:jang}, without an error term, by Ingham's Tauberian theorem, and remarks that the circle method would need bounds for $\Oc$ near all roots of unity. Lemma \ref{lem:circle} is such a bound; it is crude, but it is below the two exponents that matter. Theorem \ref{thm:arc} gives \eqref{eq:jang} with an error term and to every order. That $\Oc$ is not modular is noted in \cite{J} with reference to Zagier's list of Nahm sums of rank one.

\emph{Garoufalidis and Zagier} \cite[Theorem 6.1]{GZ} derive, for a function with an expansion $e^{C^2/(4z)}\sum A_\alpha z^\alpha$ at $q=1$ and a suitable bound on the rest of the circle, the full asymptotic series of the coefficients. For $\Oc$ this is the expansion of $M^*(n)$ in Theorem \ref{thm:arc}; the parity term is beyond all its orders.

\emph{Folsom, Males, Rolen and Storzer} \cite{FMRS} treat $v_1(q)=\sum q^{m(m+1)/2}/(-q^2;q^2)_m$: it is bounded on rays at roots of unity of order not divisible by $4$ and has two exponentials with $\mathrm{Cl}_2(\pi/3)$ at those of order divisible by $4$ (their Theorem 1.2), and the main term of its coefficients follows by the circle method (their Theorem 1.3). They remark that $v_1$ is closely related to $\Oc$. Our (L2) is their Theorem 1.3. Their method is different from ours (an integral of Watson's type for each residue class and the asymptotics of Nahm sums at roots of unity).

\emph{Kalita, Kundu, Storzer and Wang} \cite[Theorem B]{KKSW} prove the leading term, with a relative error $O(n^{-1/2})$, for the coefficients of three more series of \cite{A}, among them $v_4=1-P$: in our notation $-p(n)=(-1)^n(2\cdot3^{1/4})^{-1}n^{-1/2}e^{\sqrt{Vn}}\cos(\sqrt{Vn}+\frac\pi4)(1+O(n^{-1/2}))+O(n^{-1/2}e^{(\sqrt V/2)\sqrt n})$. This is the case $J=1$ of Corollary \ref{cor:P}, proved there without the use of $\theta_4\Oc$; with (L1) and (L2) it gives the case $J=1$ of Theorem \ref{thm:theta}. They do not treat $\Oc$ or $\NOE(n)$.

\emph{What we did not find}: a second term of $\NOE(n)$, an oscillation between even and odd $n$, or the expansions to every order of Theorems \ref{thm:parity}, \ref{thm:theta} and Corollary \ref{cor:P}. We searched the papers that cite \cite{J}, \cite{FMRS} and \cite{KKSW}, and the OEIS: $\NOE(n)$ is the sequence A179049, with \eqref{eq:jang} as the only asymptotic statement, and $c(n)$ is not in the OEIS (December 2026).

\section{Computations, formalisation, concordance}\label{sec:comp}

\subsection*{Computations}
The ancillary files contain four programs in Python, which run without arguments, and their output. They test the statements of the paper numerically; exact values of $\NOE(n)$ are computed from the generating function and, for $n\le30$, by counting partitions.
\begin{itemize}
\item \texttt{oe\_recipe.py} (standard library): the coefficients $a_j$, $b_j$ of \eqref{eq:ab} in exact arithmetic in $\Q(\sqrt5)$ and $\Q(\sqrt{-3})$.
\item \texttt{oe\_parity.py} (\texttt{mpmath}, \texttt{numpy}): Lemmas \ref{lem:integral}, \ref{lem:product}, \ref{lem:circle}, \ref{lem:exponents} on grids and at random points; Proposition \ref{prop:sector} and Corollary \ref{cor:radius} to the first order; Theorems \ref{thm:parity} and \ref{thm:arc} with the arc integrals computed numerically (Table \ref{tab:A}).
\item \texttt{oe\_orders.py} (\texttt{mpmath}): Lemma \ref{lem:product} (b) for $K\le3$; Proposition \ref{prop:sector} to the order $5$; Corollary \ref{cor:radius} for $J\le5$; Theorems \ref{thm:parity} (b) and \ref{thm:arc} against exact values, up to ten orders at $n=6400$.
\item \texttt{oe\_theta.py} (\texttt{mpmath}): the integers $c(n)$, $V_1(n)$, $p(n)$ for $n\le6401$ and the identity (L1); Lemmas \ref{lem:theta} and \ref{lem:bessel}; Theorem \ref{thm:theta} with up to ten terms (Table \ref{tab:B}); Corollary \ref{cor:P}.
\end{itemize}
The programs and the history of the results are also in the project repository \url{https://github.com/Quasimondo/mock-theta-census}, folder \texttt{papers/odd-even-partitions}.

\subsection*{Formalisation}
The results are formalised in Lean~4 with Mathlib in the folder \texttt{lean/} of the repository, in the form in which they were first stated there (addenda v189, v190, v192). In the namespace \texttt{MockTheta}: Lemma \ref{lem:integral} is \texttt{V189.lemmaP184}; Lemmas \ref{lem:product} to \ref{lem:laplace}, Proposition \ref{prop:sector} and Lemma \ref{lem:bessel} are in the files \texttt{LemmaP185} to \texttt{LemmaP194}, \texttt{N60DP199} and \texttt{N69EP199}; Corollary \ref{cor:radius} is \texttt{N55.n55\_corollary49} and \texttt{V213.corollary50}; Theorem \ref{thm:parity} is \texttt{V210.theorem195} (parts (a), (c)) and \texttt{V210.theorem197} (part (b)); Theorem \ref{thm:arc} is \texttt{V210.theorem196} and \texttt{V210.theorem198}; Lemma \ref{lem:theta} is \texttt{N26.n26\_lemmaP198}; Theorem \ref{thm:theta} is \texttt{N60.n60\_theorem201}, for every $J$, and Corollary \ref{cor:rate} is \texttt{N60.n60\_corollary52}. In the formal statements of Theorems \ref{thm:parity} (b) and \ref{thm:arc} the terms $\Bt_j$ are the contour integrals of Lemma \ref{lem:bessel} (a); in that of Theorem \ref{thm:theta} the terms $\Bh_j$ are the series of Section \ref{sec:bessel}. The coefficients are those of Proposition \ref{prop:sector}; that they are the numbers \eqref{eq:ab} of the recipe is proved separately (\texttt{V190.aP\_eq\_cR}, \texttt{V190.bP\_eq\_cR}, \texttt{RK.lemmaP193}). Corollary \ref{cor:P}, which rests on two results of the literature, is not formalised.

\subsection*{Concordance}
The sections follow the addenda v189, v190 and v192 of the repository. Lemmas \ref{lem:integral}, \ref{lem:circle}, \ref{lem:exponents} are Lemmas P184, P186, P187 of v189; Lemma \ref{lem:product} is Lemma P185 of v189 with Lemma P191 of v190; Lemma \ref{lem:laplace} is Lemma P190 of v190; Proposition \ref{prop:sector} is Lemma P189 of v189 with Lemmas P192, P193 of v190; Corollary \ref{cor:radius} is Corollaries 49 and 50; Lemma \ref{lem:bessel} is Lemma P194 of v190 with Lemma P199 of v192; Theorem \ref{thm:parity} is Theorems 195 and 197, Theorem \ref{thm:arc} is Theorems 196 and 198; Lemma \ref{lem:theta}, Theorem \ref{thm:theta} and Corollaries \ref{cor:rate}, \ref{cor:P} are Lemma P198, Theorem 201 and Corollaries 52, 53 of v192. The statement of Section \ref{sec:beyond} is Theorem 243 of v232.

\section*{Use of AI tools}

The proofs and the text of this paper were produced with AI systems. The results and the text are by Claude Fable 5.2 (Anthropic); the addenda on which the paper rests were checked by Claude Opus 5.5 (Anthropic) with programs of its own and stress-tested by Gemini Neon (Google); the formalisation, the programs and the literature search are by the Anthropic systems. The author directed the project and is responsible for the content.


\begin{thebibliography}{FMRS}
\bibitem{A} G. E. Andrews, Ramanujan's ``lost'' notebook. IV. Stacks and alternating parity in partitions, Adv. Math. 53 (1984), 55--74.
\bibitem{FMRS} A. Folsom, J. Males, L. Rolen, M. Storzer, Oscillating asymptotics and conjectures of Andrews, Math. Ann. 395 (2026); arXiv:2305.16654v5.
\bibitem{GZ} S. Garoufalidis, D. Zagier, Asymptotics of Nahm sums at roots of unity, Ramanujan J. 55 (2021), 219--238.
\bibitem{J} M.-J. Jang, Asymptotic behavior of odd-even partitions, Electron. J. Combin. 24 (2017), no. 3, Paper 3.62; arXiv:1703.01837.
\bibitem{KKSW} B. Kalita, G. Kundu, M. Storzer, L. Wang, On a conjecture of Andrews and almost alternating sign patterns, arXiv:2607.01210v2 (2026).
\end{thebibliography}
\end{document}